\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools,indentfirst,microtype}
\usepackage[width=157mm,height=235mm,centering,headheight=14pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=red,urlcolor=blue,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Disproof of two direct summand conjectures in module theory},pdfauthor={}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\im}{im}

\newcommand{\N}{\mathbb N}
\newcommand{\F}{\mathbb F}
\newcommand{\m}{\mathfrak m}
\newcommand{\pr}{\mathfrak p}
\newcommand{\sq}{^{\oplus 2}}
\newcommand{\cat}{\mathbin{{}^\frown}}

\newcommand{\unit}{^{\times}}
\allowdisplaybreaks[1]
\begin{document}
\title[Two direct summand conjectures]{Disproof of two direct summand conjectures\\ in module theory}
\date{December 31, 2026}
\begin{abstract}
We prove that, even over a commutative ring, a direct sum of indecomposable injectives can have a summand with no decomposition into indecomposable modules. This answers Matlis's question (1958) in the negative. We also disprove Condition~III of Harada and Sai (1970) for a countable direct sum in which each term has endomorphism ring $\F_2$.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}

Suppose that a module is a direct sum of indecomposable modules. Which indecomposable modules can occur as its direct summands? Does each of its direct summands admit a decomposition into indecomposable modules?

All rings have an identity and all modules are unitary left modules. Passing to the opposite ring gives the right module formulation. A module is indecomposable if it is nonzero and is not the direct sum of two nonzero submodules. A ring is local if its nonunits form a proper ideal. In particular a module with local endomorphism ring is indecomposable, since one of any two complementary idempotents is a unit.

In 1950 Azumaya \cite[Theorem 1]{Az} proved that if the terms of a direct sum have local endomorphism rings, then any decomposition into indecomposables has the same terms up to isomorphism and permutation. Moreover, every indecomposable summand is isomorphic to one of the given terms.

In 1958 Matlis \cite[Theorem 2.5 and Propositions 2.6--2.7]{Ma} proved that an indecomposable injective module has local endomorphism ring and that every injective module over a left Noetherian ring is a direct sum of indecomposable injectives. After stating Azumaya's theorem for injectives he asked the following question \cite[p.~517]{Ma}.

\medskip
\noindent\textbf{Question 1.} If a module is a direct sum of indecomposable injectives, is each direct summand a direct sum of indecomposable injectives?
\medskip

Over a left Noetherian ring the sum itself is injective. Indeed, the image of a map from a left ideal into the sum lies in a finite subsum, since the ideal is finitely generated. The map extends to the ring by injectivity of the finite subsum, so the ideal criterion for injectivity applies. Each summand is then injective and Matlis's decomposition theorem applies. Over an arbitrary ring, one can still split off an indecomposable injective from any nonzero summand. To continue splitting at a limit stage one needs a retraction onto the union of the partial sums.

Crawley and J\'onsson \cite[Theorem 7.1]{CJ} studied refinements of infinite direct decompositions. Two decompositions have isomorphic refinements if their terms can be decomposed further so that the resulting terms correspond bijectively up to isomorphism. For a decomposition into indecomposables, refinement leaves its nonzero terms unchanged. The Crawley--J\'onsson--Warfield theorem \cite[Theorem 1]{Wa} gives, in particular, an affirmative answer to the next question when each original term is countably generated. Harada and Sai formulated the property as Condition III in 1970 \cite[pp.~331--332]{HS}. Their requirement that each new term be isomorphic to an original one follows from Azumaya's theorem.

\medskip
\noindent\textbf{Question 2.} If a module is a direct sum of modules with local endomorphism rings, must each direct summand have such a decomposition?
\medskip

An affirmative answer to Question 2 would imply an affirmative answer to Question 1. Indeed, the new terms would be indecomposable summands of the original direct sum of injectives, hence isomorphic to original terms by Matlis's Proposition 2.7. In 1974 Harada \cite[\S4.2, p.~68]{Ha} explicitly asked whether Property III holds in general. Facchini \cite[p.~267]{Fa} lists Questions 2 and 1 as Problems 2 and 3, respectively.

Harada and Sai \cite[Proposition 10]{HS} proved Condition III when the whole sum is quasi-injective, that is, every homomorphism from a submodule to the sum extends to an endomorphism. For Question 1, Yamagata \cite[Theorem 1 and Corollary]{Ya} obtained a positive answer under the ascending chain condition on irreducible left ideals, where a proper left ideal is irreducible if it is not the intersection of two strictly larger left ideals. 

For a direct sum of indecomposable injectives, Lee and Lee \cite[Theorem 8 and Lemma 11]{LL} showed that every nonzero summand contains an indecomposable injective summand and is the sum of its indecomposable injective submodules. Their expression as a sum allows intersections between the submodules. Crivei \cite[Theorems 3.2 and 3.6]{Cr} proved that a summand is a direct sum of indecomposable injectives if it is countably generated or if every submodule of the ambient sum isomorphic to a direct summand is itself a direct summand. Here one specializes his torsion theory to the one in which every module is torsion.

A related example is due to Puninski \cite{Pu}. He constructed a direct sum of uniserial modules having a direct summand with no indecomposable decomposition. A module is uniserial if its submodules are linearly ordered by inclusion. In that construction one of the original terms has a nonlocal endomorphism ring \cite[Remarks 7.6(2)]{FP}.

A further formulation uses the finite topology on the endomorphism ring of a module $M$. The annihilators of finite subsets of $M$ form a base of neighborhoods of zero. Write $\operatorname{Add}(M)$ for the class of summands of direct sums of copies of $M$. If $M$ is a direct sum of modules with local endomorphism rings, the same holds for every direct sum of copies of $M$. Hence Question 2 asks whether this property passes from each such $M$ to all objects of $\operatorname{Add}(M)$. Positselski and \v S\v tov\'i\v cek \cite[Theorem 11.1 and Remarks 11.2]{PS} discuss this question in terms of topologically semiperfect rings. Their positive result assumes a countable base at zero. A countable generating set supplies such a base by taking its finite initial segments.

Put $k=\F_2$, $\N=\{0,1,\ldots\}$ and $M\sq=M\oplus M$. Our main result is the following.

\begin{theorem}\label{th:main}
There are a commutative non-Noetherian $k$-algebra $D$, a family $(E_v)_{v\in V}$ of pairwise nonisomorphic indecomposable injective $D$-modules, and a $D$-module $P$ such that, for $B=\bigoplus_{v\in V} E_v$,
\[
 P\sq\simeq B\sq,\qquad P\text{ admits no decomposition into indecomposable modules.}
\]
\end{theorem}

\begin{corollary}\label{cor:local}
A direct sum of modules with local endomorphism rings over a commutative ring can have a direct summand which is not a direct sum of modules with local endomorphism rings.
\end{corollary}
\begin{proof}
Each $E_v$ in Theorem~\ref{th:main} has local endomorphism ring. The first copy of $P$ is a summand of $B\sq$. Any decomposition of $P$ as in Question 2 would be a decomposition into indecomposables.
\end{proof}

For Question 2 one can take countably many terms, each with just two endomorphisms.

\begin{theorem}\label{th:count}
There are a unital $k$-algebra $R$, pairwise nonisomorphic $R$-modules $U_i$ $(i\in\N)$ with $\End_R(U_i)\simeq k$, and an $R$-module $L$ such that
\[
 L\sq\simeq\bigoplus_{i\in\N}U_i\sq,\qquad L\text{ admits no decomposition into indecomposable modules.}
\]
\end{theorem}

We prove Theorem~\ref{th:count} first. A change of one arrow on each two-term sequence gives $L$. A polynomial matrix removes this change on two copies. On one copy, any putative isomorphism gives a triangular matrix on each infinite increasing sequence. We choose a sequence on which the last nonzero positions of the columns increase strictly. The first basis vector then has no preimage.

For Theorem~\ref{th:main} the columns are maps between injectives. Their values depend on the input, and a map may have components outside a chosen path. We construct a ring whose elements allow us to kill these components and to test all finite initial segments of the path on one input. Suitable monomials reduce the last surviving entry to the socle over a local ring.

\section{Last nonzero positions}\label{sec:ramsey}

For an infinite $X\subseteq\N$, let $[X]^\omega$ consist of the strictly increasing infinite sequences in $X$. We identify each sequence with its range. A cylinder specifies a finite initial segment. These cylinders form a base for the topology. Let $\sigma$ delete the first term. We use the following special case of the argument of Galvin and Prikry \cite{GP}.

\begin{lemma}\label{lem:ramsey}
Let $d:[\N]^\omega\to\{1,2,\ldots\}$ be such that $\{d>n\}$ is open for every $n\in\N$. There is an $x$ for which the integers $p+d(\sigma^p x)$ increase strictly with $p$.
\end{lemma}
\begin{proof}
For a finite increasing sequence $s$, possibly empty, and an infinite set $X$ above $s$, let $[s,X]$ consist of the concatenations $s\cat W$ with $W\in[X]^\omega$. We first prove that for an open set $O$ there is an infinite $Y\subseteq X$ such that $[s,Y]$ is contained in $O$ or disjoint from $O$.

Say that an infinite tail $Y$ accepts a prefix $t$ if $[t,Y]\subseteq O$, and rejects $t$ if no infinite subset of $Y$ accepts it. Either decision persists under thinning. If some infinite subset of $X$ accepts $s$, we are done. Otherwise $X$ rejects $s$. Choose $y_0<y_1<\cdots$ from $X$ successively. After choosing $y_i$, thin the remaining infinite tail to decide all prefixes $s\cat t$ with $t\subseteq\{y_0,\ldots,y_i\}$ in increasing order. There are only finitely many decisions at this step, and each is achieved by passing to an accepting subset if one exists. In $Y=\{y_i:i\in\N\}$ the tail after each such prefix decides it, using the stage at which its last term was chosen.

If the entire tail of $Y$ after a prefix $t$ rejects $t$, only finitely many possible next terms $y\in Y$ satisfy $[t\cat(y),\{z\in Y:z>y\}]\subseteq O$. Otherwise the set of those next terms accepts the prefix, by considering the first term of any infinite subsequence of that set. Select an infinite $Z\subseteq Y$ successively, avoiding at each step these finitely many exceptions for every prefix formed from earlier selections after $s$. All the resulting prefixes are rejected. A member of $O\cap[s,Z]$ would have a finite prefix extending $s$ whose cylinder lies in $O$, a contradiction. This proves the assertion for open sets, including sets open relative to $[s,X]$.

We next thin $\N$ to an infinite $Y=\{y_0<y_1<\cdots\}$ on which $d$ is continuous. After choosing $y_i$, apply the assertion to the remaining tail for each $t\subseteq\{y_0,\ldots,y_i\}$ and each open set $\{d>n\}$ with $n\le i$, keeping the prefix $t$ fixed. For $W\in[Y]^\omega$ and a fixed $n$, take $y_i\in W$ with $i\ge n$. The prefix of $W$ through $y_i$ now decides $d>n$ on $[Y]^\omega$. Taking $n=d(W)-1$ and $n=d(W)$ shows local constancy.

The set of $W\in[Y]^\omega$ with $d(W)\le d(\sigma W)$ is therefore relatively open. Apply the open case with empty prefix. On a homogeneous infinite subset the opposite inequality would give an infinite strictly decreasing sequence of positive integers by successive deletions. Hence the increasing enumeration $x$ of this subset satisfies $d(\sigma^p x)\le d(\sigma^{p+1}x)$ for every $p$, as required.
\end{proof}

\section{A countable sum of modules with endomorphism ring \texorpdfstring{$\F_2$}{F2}}\label{sec:quiver}

\subsection{Two representations}
Let $Q$ be the quiver whose vertices are the nonempty finite and infinite strictly increasing sequences in $\N$. There are three kinds of arrows.
\begin{enumerate}
\item From a sequence to each nonempty proper initial segment.
\item From each nonempty proper tail of a sequence to that sequence. A tail is obtained by deleting finitely many initial terms.
\item From $(i)$ to $(i,j)$ for $i<j$.
\end{enumerate}
Let $R$ be the unitization of the path algebra $kQ$. Paths are finite, multiplication is composition from right to left, and a noncomposable product is zero. The unitization adjoins an identity to the $k$-algebra of finite linear combinations of paths. For each representation take the direct sum of its vertex spaces. A length-zero path acts by the vertex projection, an arrow acts by its given map on the source space and by zero elsewhere, and the identity acts identically. These actions give a left $R$-module. A homomorphism preserves each vertex space by the projection identities. Conversely, vertex maps commuting with the arrows commute with every path and define a homomorphism. Direct sums are taken vertexwise, as are images of idempotents.

For $i\in\N$ put $U_i(x)=k$ if $i$ occurs in $x$, and $U_i(x)=0$ otherwise. An arrow acts identically if both spaces are $k$, and by zero otherwise. The scalar of an endomorphism at a vertex containing $i$ equals its scalar at the prefix ending in $i$, by the first kind of arrow. The second kind equates the latter scalar with the one at $(i)$. For equal vertices no arrow is needed. Thus $\End_R(U_i)=k$, and the singletons distinguish the $U_i$.

Set $U=\bigoplus_i U_i$. At $x=(x_0,x_1,\ldots)$ write $e_p$ for the basis vector corresponding to $x_p$, numbering positions from zero. Both $U$ and $L$ have space $\bigoplus_{p<|x|}ke_p$, where $|x|=\omega$ for an infinite sequence. Both use the initial projections and tail inclusions on the first two kinds of arrows. On $(i)\to(i,j)$ take
\[
 U:\ e_0\longmapsto e_0,\qquad L:\ e_0\longmapsto e_0+e_1.
\]
These prescriptions define $L$ since the path algebra imposes no further relations.

\subsection{The square}
For an indeterminate $X$ consider the matrix
\begin{equation}\label{eq:T}
 T(X)=\begin{pmatrix}1+X&X^2\\ X^2&1+X+X^2+X^3\end{pmatrix},\qquad
 T(X)^{-1}=\begin{pmatrix}1+X+X^2+X^3&X^2\\ X^2&1+X\end{pmatrix}.
\end{equation}
Indeed, in characteristic two $(1+X)(1+X+X^2+X^3)+X^4=1+X^4+X^4=1$. Thus the second matrix is the adjugate of the first and is its inverse.

\begin{lemma}\label{lem:quiversquare}
There is an isomorphism $U\sq\simeq L\sq$.
\end{lemma}
\begin{proof}
Let $S_xe_p=e_{p+1}$ if the latter position exists and $S_xe_p=0$ otherwise. These shifts commute with initial projections, since the last retained vector shifts out of the prefix, and with tail inclusions, since both sides increase the position by one within the tail. Hence $T(S_x)$ respects both kinds of arrows. At a singleton it is the identity. At a pair, $S_x^2=0$ and $T(S_x)=I+S_x I$. Grouping the coordinates by position, the map takes $(v,0)$ to $(v,v)$ for $v\in k^2$. This is exactly the third arrow condition from $U\sq$ to $L\sq$. The vertexwise inverses in \eqref{eq:T} commute with the arrows in the reverse direction, so $U\sq\simeq L\sq$.
\end{proof}

\subsection{Indecomposable summands}
For a homomorphism between any finite sums of $U$ and $L$, write $A_x(q,p)$ for its block from position $p$ to position $q$ at $x$. Every column is finitely supported, because the input block has finite dimension and the target is a direct sum. If $q<p$, projection onto the prefix through $q$ kills the input and retains the output at $q$, so $A_x(q,p)=0$. For $p\le q$, first project onto the prefix through $q$ and then use the inclusion of its tail starting at $p$. This gives
\begin{equation}\label{eq:interval}
 A_x(q,p)=A_{(x_p,\ldots,x_q)}(q-p,0).
\end{equation}
In particular the diagonal blocks are determined by the singletons.

\begin{lemma}\label{lem:quiverterms}
Every indecomposable summand of $U\sq$ is isomorphic to some $U_i$.
\end{lemma}
\begin{proof}
Let $f$ be a nonzero idempotent on $U\sq$. If all its singleton blocks vanish, then it is strictly lower triangular at every finite vertex, hence nilpotent there. Idempotence gives zero at each such vertex and \eqref{eq:interval} gives zero everywhere. Thus some entry at a singleton $(i)$ is $1$. Composing the corresponding inclusion $U_i\to U\sq$, the map $f$, and the corresponding projection $U\sq\to U_i$ gives an endomorphism of $U_i$ with scalar $1$. The identity of $U_i$ therefore factors through $\im f$, so $U_i$ splits off $\im f$. If $\im f$ is indecomposable, it is isomorphic to $U_i$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:count}]
By Lemma~\ref{lem:quiversquare}, $L$ is a summand of $U\sq$. By Lemma~\ref{lem:quiverterms}, each term of an indecomposable decomposition of $L$ would be isomorphic to some $U_i$. At $(i)$ the dimension of $L$ is one, forcing each $U_i$ to occur exactly once. Such a decomposition would give an isomorphism $A:U\to L$.

At a singleton the scalar of $A$ is $1$, since $k\unit=\{1\}$. Commutation with the third arrow forces the first column at each pair to be $(1,1)^{\mathrm t}$. By \eqref{eq:interval} both the diagonal and the first subdiagonal of every $A_x$ consist of ones. For infinite $x$ set
\[
 d(x)=\max\{q:A_x(q,0)\ne0\}.
\]
This is finite and positive. Each condition $A_x(q,0)\ne0$ depends on the prefix through $q$, so $\{d>n\}$ is open. By Lemma~\ref{lem:ramsey} choose $x$ such that $p+d(\sigma^p x)$ increases strictly. These integers are precisely the last nonzero positions of the columns by \eqref{eq:interval}. In any nontrivial finite linear combination, the last selected column contributes alone at its last nonzero position, which is positive. Thus $e_0$ has no preimage under $A_x$, a contradiction.
\end{proof}

For each $i$ there are uncountably many infinite vertices starting with $i$, one for each infinite subset of $\{i+1,i+2,\ldots\}$. The only arrows entering any such vertex come from proper tails, on which $U_i$ vanishes. Consequently the submodule generated by countably many vectors of $U_i$ has zero value at every such vertex outside the union of their finite vertex supports. In particular no $U_i$ is countably generated.

\section{A commutative ring and its injective modules}\label{sec:ring}

For each finite set of immediate predecessors, binary branches provide two tests at a common successor. A supply of distinct copies of the binary tree will allow us to preserve certain coefficients when we pass to later vertices.

\subsection{Vertices and parameters}
Construct a directed graph on a set $V$ in levels indexed by $\N$. Order the vertices by reachability, allowing a path of length zero. Start with the empty set of predecessors. Subsequently process each nonempty finite antichain $G$ exactly once, immediately after the highest level represented in $G$. For each $G$ create $\aleph_2$ disjoint copies of the set $\{0,1\}^{<\omega}$ of finite binary words, including the empty word. The new vertices lie at level zero for $G=\varnothing$, and otherwise one level above the highest level in $G$. Each new vertex $w$ has precisely the arrows $v\to w$ with $v\in G$ entering it. Write $\partial w=G$. We call each copy a tree. Its binary order labels vertices of the same level. All graph arrows come from the predecessor sets.

Write $\downarrow w=\{v:v\le w\}$ and $\downarrow G=\bigcup_{v\in G}(\downarrow v)$. Then
\[
 \downarrow w=\downarrow\!\bigl(\partial w\bigr)\cup\{w\}.
\]
Induction gives finiteness of $\downarrow w$. Each arrow $v\to w$ is a cover, since a longer path from $v$ to $w$ would pass through another member of the antichain $\partial w$. An infinite directed path $\gamma$ is called admissible if $\bigcup_{w\in\gamma}\partial w$ meets each tree in at most one vertex.

Begin with six commuting indeterminates $a_w,b_w,c_w,u_w,t_w,Q_w$ for each $w\in V$, over $k$. Impose the relations
\begin{equation}\label{eq:ring}
 t_w^2=a_wt_w=0,\qquad a_wu_w-b_wc_w=\sum_{v\in \partial w}t_v .
\end{equation}
We specify families $s$ of factors $q_{s,h}$ with finite sets of marks $T_{s,h}\subset V$. The marks include all vertices whose variables occur in the factor. For every $s$ and $z$ we require $\{h:z\in T_{s,h}\}$ to be finite.
\begin{enumerate}
\item A branch $r$ consists of a tree and an infinite binary word in that tree. For each of its finite prefixes $w$, use $a_w$ if the next bit is zero and $b_w$ if it is one. Mark $\{w\}$.
\item For an admissible path $\gamma$, take $a_wb_w$ at each vertex $w$ on it, with mark $\{w\}$.
\item Use every sequence indexed by $\N$ of nonzero polynomials in the $Q$-variables with marks as above. The marks are part of the data. A factor may be $1$.
\end{enumerate}
A lower set contains every predecessor of each of its vertices. For a finite lower set $F$ put
\[
 I_s(F)=\{h:T_{s,h}\cap F\ne\varnothing\},\qquad
 q_s(J)=\prod_{h\in J}q_{s,h}\quad(J\text{ finite}).
\]
Here $I_s(F)$ is finite, and an empty product is one. Adjoin variables $y_s^F$ for all $s,F$ and impose
\begin{equation}\label{eq:transfer}
 y_s^F=q_s\bigl(I_s(H)\setminus I_s(F)\bigr)y_s^H\qquad(F\subseteq H).
\end{equation}
Denote the resulting commutative $k$-algebra by $D$. For the first two families we also write $Y_r^F$ and $Z_\gamma^F$, respectively. Sending all generators except the $Q_w$ to zero gives a surjection onto $k[Q_w:w\in V]$. The ideals generated by successive finite initial segments of any sequence of distinct $Q_w$ increase strictly in this quotient. Thus $D$ is non-Noetherian.

\subsection{Local coordinates}
For each finite lower set $F$ let $K_F$ be the rational function field over $k$ in the independent variables
\[
 a_z,b_z,c_z,Q_z\quad(z\notin F),\qquad y_s^F\quad(\text{all }s).
\]
Over $K_F$ take the six variables at each vertex of $F$ subject to \eqref{eq:ring} there, and localize at the ideal generated by these internal variables. The resulting Noetherian local ring $A_F$ has maximal ideal $\m_F$ generated by the internal variables and residue field $K_F$. We use the same symbols for the generators and their images.

\begin{lemma}\label{lem:local}
There is a map $D\to A_F$ inducing an isomorphism $D_{\pr_F}\simeq A_F$, where $\pr_F$ is the inverse image of $\m_F$. If $F\subseteq H$, then $\pr_F\subseteq\pr_H$, and under the localization $A_H\to A_F$ one has the purely transcendental extension
\begin{equation}\label{eq:field}
 K_F=K_H(a_z,b_z,c_z,Q_z:z\in H\setminus F).
\end{equation}
\end{lemma}
\begin{proof}
Use the indicated coordinates on $F$ and on the external independent variables. For $z\notin F$ set
\[
 t_z=0,\qquad u_z=\frac{b_zc_z+\sum_{v\in \partial z\cap F}t_v}{a_z}.
\]
For any finite lower set $H$ use
\begin{equation}\label{eq:y}
 y_s^H=\frac{q_s(I_s(F)\setminus I_s(H))}{q_s(I_s(H)\setminus I_s(F))}\,y_s^F.
\end{equation}
Every denominator factor has marks disjoint from $F$, so is a nonzero polynomial in external independent variables. For $H\subseteq H'$, an index added to $I_s(H)$ either removes a numerator factor if it lies in $I_s(F)$, or adds a denominator factor otherwise. Multiplying by the added factors recovers the old expression in both cases. Thus \eqref{eq:transfer} holds, and \eqref{eq:ring} follows by substitution.

The inverse image $\pr_F$ is prime since the residue field is a domain. In $D_{\pr_F}$ every nonzero polynomial in the defining variables of $K_F$ is a unit by its nonzero residue. This embeds $K_F$ there. The relations eliminate the external $t_z,u_z$ as above, and applying \eqref{eq:transfer} to $F,H$ inside $F\cup H$ gives \eqref{eq:y} since $I_s(F\cup H)=I_s(F)\cup I_s(H)$. A common index contributes to neither product in \eqref{eq:y}, even when its factor is a nonunit. The internal variables satisfy the specified relations. Every polynomial in them with nonzero constant term over $K_F$ maps to a unit of $D_{\pr_F}$ by reduction modulo its maximal ideal. This defines the inverse map from $A_F$. The two composites fix the generators and hence their inverted elements.

Suppose $F\subseteq H$. With the new coordinates in \eqref{eq:field} and those external to $H$ fixed, each $y_s^H$ is obtained from $y_s^F$ by multiplying by a nonzero rational function in these coordinates alone. The change is invertible on every finite set of parameters. This proves the independence and field identity in \eqref{eq:field}. Modulo $\m_F$ the variables in $F$ vanish, and at $z\in H\setminus F$ we have $t_z=0$ and $u_z=b_zc_z/a_z$. Each nonzero new coordinate, including this value of $u_z$, is homogeneous of degree one when all new independent coordinates are scaled by one indeterminate over $K_H$. Thus every denominator for $A_H$ retains its nonzero degree-zero term after reduction. The substitution extends to $A_H\to A_F$, compatibly with $D$ by \eqref{eq:y}. In particular every element of $D\setminus\pr_H$ becomes a unit in $A_F$, proving the inclusion of primes.
\end{proof}

\subsection{Injectives}
Use a vertex subscript $v$ on $A,K,\m,\pr$ to mean the lower set $\downarrow v$. For $v\le w$ denote the localization by $\iota_{wv}:A_w\to A_v$. Define
\begin{equation}\label{eq:dual}
 E_v=\bigcup_{N\ge1}\Hom_{K_v}(A_v/\m_v^N,K_v),\qquad
 (d\lambda)(x)=\lambda(dx)\quad(d,x\in A_v).
\end{equation}
We regard the functionals as maps on $A_v$ by precomposition with the quotient maps. Write $\alpha_v$ for the residue map. In particular $E_v$ is a $D$-module by restriction of scalars.

\begin{lemma}\label{lem:inj}
Each $E_v$ is injective over both $A_v$ and $D$. Its $A_v$-socle is essential and equals $K_v\alpha_v$. Its $D$-endomorphism ring is local. There is a $\beta_v\in E_v$ with $t_v\beta_v=\alpha_v$. Moreover,
\[
 \Hom_D(E_v,E_w)=0\quad\text{if }v\nleq w,
\]
and for $v\le w$ every $D$-map $E_v\to E_w$ is $A_w$-linear.
\end{lemma}
\begin{proof}
Let $J$ be an ideal of $A_v$ and $f:J\to E_v$ an $A_v$-map. Since $A_v$ is Noetherian, finitely many generators of $J$ give a common $N$ with $\m_v^N f(J)=0$. We recall the short Artin--Rees argument for the required containment. For an indeterminate $X$ the graded algebra $\bigoplus_{j\ge0}\m_v^jX^j$ is generated over $A_v$ by the finitely many internal variables times $X$, hence is Noetherian by the Hilbert basis theorem. Its homogeneous ideal $\bigoplus_{j\ge0}(J\cap\m_v^j)X^j$ has finitely many homogeneous generators, of degrees at most $c$, say. In degree $M=N+c$ their coefficients are multiplied by elements of $\m_v^N$. Thus $J\cap\m_v^M\subseteq\m_v^N J$.

It follows that $z\mapsto f(z)(1)$ induces a $K_v$-linear functional on the image of $J$ in $A_v/\m_v^M$. Extend it to the whole quotient by extending a basis, obtaining $\lambda\in E_v$. For $z\in J$ and $x\in A_v$,
\[
 (z\lambda)(x)=\lambda(zx)=f(zx)(1)=f(z)(x).
\]
Thus $f$ extends to $A_v$. To deduce injectivity, we use the ideal test as follows. Given a map from a submodule of a module, choose a maximal extension by Zorn's lemma, taking unions along chains. If its domain $W$ misses a vector $x$, write $g$ for the extension. The map $a\mapsto g(ax)$ on the ideal $\{a:ax\in W\}$ is multiplication by some $\lambda$. Then $w+ax\mapsto g(w)+a\lambda$ is well defined by that ideal identity and extends $g$, a contradiction.

A $D$-map $f:M\to E_v$ extends uniquely to the localization of its source at $\pr_v$, by sending $x/s$ to $s^{-1}f(x)$. Localization preserves inclusions, since a fraction is zero precisely when some allowed denominator kills its numerator. Applying injectivity over $A_v$ to the localized inclusion and restricting back proves injectivity over $D$.

The elements killed by $\m_v$ are exactly the functionals factoring through the residue field, hence form $K_v\alpha_v$. This is the socle, the sum of the simple $A_v$-submodules. For $0\ne\lambda\in E_v$ choose an internal monomial $r$ of largest total degree with $r\lambda\ne0$, allowing $r=1$. The degree is bounded by \eqref{eq:dual}. Each generator of $\m_v$ kills $r\lambda$, so
\begin{equation}\label{eq:socle}
 r\lambda=\lambda(r)\alpha_v,\qquad \lambda(r)\ne0.
\end{equation}
Thus the socle meets every nonzero submodule, which is essentiality.

Every $D$-endomorphism commutes with the inverses of the denominators and is $A_v$-linear. If it acts nontrivially on the socle it is injective by essentiality. Its image splits by injectivity of $E_v$ and contains the socle, so the complement vanishes. Thus the nonunits are exactly the kernel of restriction to the socle. This proves locality and indecomposability.

Send $t_v$ to $\varepsilon$ and every other internal variable to zero in $K_v[\varepsilon]/(\varepsilon^2)$. Since $v$ is maximal in $\downarrow v$, $t_v$ occurs in no predecessor sum there. All relations hold and every local denominator retains its nonzero constant term. Taking the coefficient of $\varepsilon$ gives $\beta_v$, which kills $\m_v^2$ and satisfies $\beta_v(t_vx)=\alpha_v(x)$.

Finally, $a_v$ acts locally nilpotently on $E_v$, whereas it is invertible on $E_w$ for $v\nleq w$. This proves the vanishing. If $v\le w$, every element outside $\pr_w$ acts invertibly on both modules by Lemma~\ref{lem:local}, so every $D$-map commutes with its inverse.
\end{proof}

In particular $E_v\simeq E_w$ forces $v=w$. Along each arrow $v\to w$ the prime inclusion is strict, since $a_w\in\pr_w\setminus\pr_v$.

\section{An operator on the product}\label{sec:operator}

Put
\[
 \widehat B=\prod_{v\in V}E_v,\qquad B=\bigoplus_{v\in V}E_v,\qquad
 B_0=\bigoplus_{v\in V}\ker(t_v:E_v\to E_v).
\]
For a matrix of $D$-maps we write the target index first. Matrices with entries zero unless $v\le w$ in position $(w,v)$ act on the product, since row $w$ uses only $\downarrow w$. Products are ordinary matrix products with finite sums in each entry. A map between finite powers of $B$ has this form by Lemma~\ref{lem:inj}, so its matrix also acts on the corresponding products. Equalities on the sums give equalities of these matrices by testing one coordinate at a time. Each map between finite powers of $B$ preserves the corresponding sums of copies of $B_0$. Indeed, diagonal entries commute with $t_v$, while for $v<w$ the element $t_w$ is zero in $A_v$ and kills the image in $E_w$.

We construct a matrix $S$ supported on the arrows. The two properties needed below are that $S$ preserves $B_0$ and that $S^2$ sends $B$ into $B_0$.

\subsection{Coefficient extraction}
Fix $v\to w$. By \eqref{eq:field}, $K_v$ is rational over $K_w$ in the coordinates $a_z,b_z,c_z,Q_z$ for $z\in \downarrow w\setminus \downarrow v$. Replace every such coordinate $x$ by $\rho X_x$, with $\rho$ and the directions $X_x$ algebraically independent over $K_w$. This gives an embedding, as distinct monomials have distinct direction monomials. Write $A,B',C$ for the directions of $a_w,b_w,c_w$. For a variable $u$ the operation $[u^j]$ takes the coefficient of $u^j$ in the Laurent expansion at zero over the field of the other variables. For a rational function this expansion is obtained by factoring a power of $u$ out of its denominator and inverting the remaining series with nonzero constant term.

Define $\mathcal L_{wv}:K_v\to K_w$ by first taking $[\rho^{-2}]$, then $[C^0]$, $[A^{-1}]$, $[(B')^{-1}]$ in that order, and finally the constant coefficient in each remaining direction in a fixed order. All these operations are $K_w$-linear. Set
\begin{equation}\label{eq:S}
 (S_{wv}\lambda)(d)=\mathcal L_{wv}\bigl(\lambda(\iota_{wv}d)\bigr)\qquad(d\in A_w,\ \lambda\in E_v).
\end{equation}
At all other positions put $S_{wv}=0$.

\begin{lemma}\label{lem:order}
Formula \eqref{eq:S} defines an $A_w$-linear map $E_v\to E_w$ for each arrow, and
\begin{equation}\label{eq:test}
 t_wS_{wv}=0,\qquad S_{wv}\left(\frac{\alpha_v}{a_wb_w}\right)=\alpha_w .
\end{equation}
\end{lemma}
\begin{proof}
The functional in \eqref{eq:S} is $K_w$-linear. Let $\lambda$ vanish on $\m_v^N$. The truncated algebra $A_v/\m_v^N$ is obtained by scalar extension from a finite-dimensional $k$-algebra. Indeed, the relations and the truncation are defined over $k$, monomials of degree less than $N$ span, and local denominators already have inverses by the finite geometric series in the nilpotent ideal. Choose a $k$-basis from among these monomials before extending scalars. In particular multiplication of basis elements has structure constants in $k$.

After the substitution, work in the formal Laurent series ring in $\rho$ with coefficients in the truncated $k$-algebra extended to the field $K_w(X_x:x\text{ new})$. The old internal variables belong to an ideal whose $N$th power vanishes. For a new vertex $z$ the variable $t_z$ vanishes, $a_z,b_z,c_z,Q_z$ have degree one in $\rho$, and
\[
 u_z=\rho\frac{X_{b_z}X_{c_z}}{X_{a_z}}
      +\rho^{-1}\frac{\sum_{h\in \partial z\cap \downarrow v}t_h}{X_{a_z}}.
\]
In a nonzero term of a product of $m$ internal generators of $A_w$, let $p$ count old factors and $q$ count negative-degree choices in this formula. Then $p+q\le N-1$ and the degree is
\[
 m-p-2q\ \ge\ m-2(N-1).
\]
A denominator in $A_w$ is $c+h$, with $c\in K_w\unit$ and $h$ a polynomial without constant term in the internal variables. In $c^{-1}\sum_{j\ge0}(-h/c)^j$ the $j$th summand has degrees at least $j-2(N-1)$. Hence each coefficient receives only finitely many contributions. Multiplication by $c+h$ gives one, so this is the inverse in the Laurent series algebra. A numerator in the $m$th power of the internal ideal times the $j$th summand has degrees at least $m+j-2(N-1)$ by the same count.

Take a common lower bound $b$ for the Laurent degrees of the finitely many nonzero basis values of $\lambda$, with $b=0$ if all vanish. Applying $\lambda$ to an element of $\m_w^m$ after localization thus gives degrees at least $m-2(N-1)+b$. For $m$ large enough this exceeds $-2$, proving membership in $E_w$. For $a,d\in A_w$, evaluating $S_{wv}((\iota_{wv}a)\lambda)$ at $d$ gives $(S_{wv}\lambda)(ad)$, which proves linearity. Also $\iota_{wv}t_w=0$.

On reducing modulo $\m_v$, the constant coefficient in $\rho$ of $\iota_{wv}d$ is the residue $\alpha_w(d)$ and all other degrees are positive, by the scaling argument in Lemma~\ref{lem:local}. Division by $a_wb_w$ contributes $\rho^{-2}A^{-1}(B')^{-1}$. The successive extractions give \eqref{eq:test}.
\end{proof}

\subsection{Finite support after two steps}
For $\lambda\in E_v$ fix a truncation and a monomial basis as in the last proof. Write its finitely many values as rational functions of the defining variables of $K_v$. Record the vertices at which an $a,b,c$ occurs explicitly, and the branches and paths whose parameters occur. Each list is finite. A recorded branch chooses its factor at each of its prefixes in its own tree.

\begin{lemma}\label{lem:support}
For an arrow $v\to w$ suppose $t_v\lambda=0$. Then $S_{wv}\lambda=0$ unless at least one of the following holds.
\begin{enumerate}
\item The vertex $w$ is recorded explicitly for $a,b,c$.
\item A recorded path contains $w$.
\item Two recorded branches choose different factors at $w$.
\end{enumerate}
For arbitrary $\lambda$, the third alternative can be replaced by the presence of at least one recorded branch through $w$. In either case the output can be recorded using subsets of the three original lists.
\end{lemma}
\begin{proof}
When passing from $K_v$ to coordinates over $K_w$, each parameter $y_s^{\downarrow v}$ is replaced according to \eqref{eq:transfer}. The added factors have marks disjoint from $\downarrow v$. For the first two kinds of families they involve only new vertices, and for the third kind they involve only $Q$-variables. Assume that none of the three alternatives holds. Then the basis values of $\lambda$ after substitution are independent of $C$ and involve at most one of $A,B'$, the same one for all the values. This remains true of every Laurent coefficient in $\rho$.

For $t_v\lambda=0$ we may calculate modulo $(t_v)$ as well as $\m_v^N$, since $\lambda$ vanishes on $t_vA_v$. The other members of $\partial w$ are incomparable with $v$, so their $t$-variables already vanish in $A_v$. Thus $u_w$ reduces to $\rho B'C/A$. In the expansion of a test element $d\in A_w$ the only factors involving these three directions are
\[
 A,\quad B',\quad C,\quad B'C/A
\]
with nonnegative multiplicities. Indeed the other new vertices precede $w$, and the inverses of local denominators expand over $K_w$ as in Lemma~\ref{lem:order}. At the required degree the expansion is finite. Taking $[C^0]$ removes every term containing either of the last two factors. The remaining monomials have nonnegative powers of $A,B'$. Multiplication by a rational function of just one of these directions cannot give exponent $-1$ in both. The extraction is zero.

For arbitrary $\lambda$ assume that the first two alternatives fail and that no recorded branch goes through $w$. Now its basis values are independent of all three directions. The additional term $\rho^{-1}t_v/A$ in $u_w$ supplies no negative power of $B'$, so the extraction again vanishes.

To record the output, test only on internal basis monomials of a sufficiently high truncation at $w$. They introduce no arbitrary coefficients from $K_w$. In rewriting the old basis values, all new $a,b,c$ introduced by the parameter relations belong to $\downarrow w\setminus \downarrow v$, and their directions are eliminated by extraction. Auxiliary factors may introduce external $Q$-variables. Rational operations and coefficient extraction preserve the field generated by the remaining coefficients, and monomial reduction uses constants in $k$. Hence no new external $a,b,c$, branch or path labels are required.
\end{proof}

\begin{proposition}\label{prop:finite}
The matrix $S$ satisfies $S(B_0)\subseteq B_0$ and $S^n(B)\subseteq B_0$ for every $n\ge2$.
\end{proposition}
\begin{proof}
For fixed $v$ the immediate successors are incomparable. Each recorded path meets at most one of them. Two branches can choose opposite factors only at their first divergence in the same tree. Hence the three alternatives of Lemma~\ref{lem:support} give only finitely many possible outputs for $\lambda\in\ker t_v$. Each output is killed by the corresponding $t_w$ by \eqref{eq:test}.

For arbitrary $\lambda\in E_v$ consider pairs $v\to w\to z$ with $S_{zw}S_{wv}\lambda\ne0$. Outside finitely many $w$, the first step requires $w$ to belong to one of finitely many trees. The finitely many exceptional $w$ give only finitely many pairs by the preceding paragraph. At the second step the three alternatives apply with lists contained in the original ones. Explicit vertices and first divergences give finitely many $z$, each with finitely many predecessors. For a recorded path $\gamma$, the possible $w$ with $w\to z$ for some $z\in\gamma$ belong to $\bigcup_{z\in\gamma}\partial z$. Admissibility allows at most one such $w$ in each of our finitely many trees. Each such $w$ again gives finitely many outputs. This proves finiteness for two steps. Each input in $B$ uses only finitely many $v$, so $S^2(B)\subseteq B_0$. Induction using $S(B_0)\subseteq B_0$ completes the proof.
\end{proof}

In fact $S(B)\nsubseteq B$. Take a tree with predecessor set $\{v\}$ and its branch $r$ choosing $b_w$ throughout. Put $\lambda=\beta_v/Y_r^{\downarrow v}$, using the inverse in $K_v$. At every $w$ on this branch, $Y_r^{\downarrow v}=b_wY_r^{\downarrow w}$. Since $\beta_v(1)=0$ and $\beta_v(t_v)=1$, evaluation at $u_w$ gives
\[
 (S_{wv}\lambda)(u_w)=\mathcal L_{wv}\left(\frac{1}{a_wb_wY_r^{\downarrow w}}\right)
 =\frac{1}{Y_r^{\downarrow w}}\ne0.
\]
This is why we work on the product before restricting polynomial matrices to the sum.

\section{The summand and a necessary isomorphism}\label{sec:idempotent}

Let $e_{ij}$ be the usual two-by-two matrix units over $k$. Recall $T$ from \eqref{eq:T}. For $1\le i,j\le2$ consider $T(X)e_{ij}T(X)^{-1}$. Modulo $X^2$ both outside factors are $(1+X)I$, so the product is $e_{ij}$ modulo $X^2$. Evaluate at $S$ on $\widehat B\sq$. By Proposition~\ref{prop:finite} each product preserves $B\sq$. Write $f_{ij}$ for its restriction. The identities
\[
 f_{ij}f_{hl}=\delta_{jh} f_{il},\qquad f_{11}+f_{22}=1
\]
follow by cancellation on the product, where $\delta_{jh}$ is the Kronecker delta. Hence $B\sq=f_{11}B\sq\oplus f_{22}B\sq$ and the two summands are isomorphic via $f_{21}$ and $f_{12}$. Put
\[
 e=f_{11},\qquad P=eB\sq .
\]
We have proved $P\sq\simeq B\sq$. More explicitly, put
\[
 b(X)=\binom{1+X}{X^2},\qquad a(X)=(1+X+X^2+X^3,\ X^2).
\]
The first column and inverse first row give $a(X)b(X)=1$ and
\begin{equation}\label{eq:idempotent}
 b(X)a(X)=
 \begin{pmatrix}
 1+X^4&X^2+X^3\\
 X^2+X^3+X^4+X^5&X^4
 \end{pmatrix}.
\end{equation}
This is the polynomial for $e$. In particular its block $e_{vv}$ on $E_v\sq$ is $\operatorname{diag}(1,0)$, since every positive power of $S$ has zero diagonal. Thus the projection of $P$ onto the first copy of each $E_v$ is onto. A countable set of elements of $B\sq$ has countable union of supports, so $P$ is not countably generated.

\begin{lemma}\label{lem:type}
Every indecomposable summand of $B\sq$ is isomorphic to some $E_v$. If $P$ is a direct sum of indecomposable modules, then $P\simeq B$.
\end{lemma}
\begin{proof}
Let $p$ be an idempotent with nonzero indecomposable image $N$. If every $p_{vv}$ is zero, the submatrix on any $\downarrow w$ is strictly triangular in a linear ordering extending the partial order. Restriction to this finite lower set preserves products, since every intermediate vertex preceding a vertex of $\downarrow w$ lies in $\downarrow w$. The submatrix is both idempotent and nilpotent, so zero. All entries occur in such submatrices, a contradiction.

A nonzero $p_{vv}$ is an idempotent on $E_v\sq$. Its image meets $(K_v\alpha_v)\sq$ nontrivially, by the maximal-degree monomial argument of \eqref{eq:socle} applied to a nonzero pair. It fixes the intersection, so some entry acts nontrivially on $K_v\alpha_v$. That entry is invertible by Lemma~\ref{lem:inj}. It factors as $E_v\to N\to E_v$ by coordinate inclusion and projection. Composing with the inverse splits $E_v$ off $N$, hence $N\simeq E_v$.

Now group a proposed decomposition of $P$ by these types. For a cardinal $\mu$ write $E_v^{(\mu)}$ for the direct sum of $\mu$ copies. There are maps $i:\bigoplus_v E_v^{(\mu_v)}\to B\sq$ and $r$ in the reverse direction with $ri=1$ and $ir=e$. A component starting and ending at $v$ can pass only through $v$, by Lemma~\ref{lem:inj} and antisymmetry. This holds for infinite multiplicities too, since for each vector the intermediate sum has finite support. Consequently
\[
 r_{vv}i_{vv}=1_{E_v^{(\mu_v)}},\qquad i_{vv}r_{vv}=e_{vv}.
\]
Thus $E_v^{(\mu_v)}\simeq\im e_{vv}\simeq E_v$, and indecomposability gives $\mu_v=1$.
\end{proof}

Suppose henceforth that $P$ has an indecomposable decomposition. Choose a column $F=(F_1,F_2)^{\mathrm t}:B\to B\sq$ and a row $G=(G_1,G_2):B\sq\to B$ with $FG=e$ and $GF=1$ by Lemma~\ref{lem:type}. From $eF=F$ and $Ge=G$ one gets $(F_2)_{vv}=(G_2)_{vv}=0$. The diagonal equations for $FG$ and $GF$ give $(F_1)_{vv}(G_1)_{vv}=(G_1)_{vv}(F_1)_{vv}=1$. If $J$ is the diagonal automorphism of $B$ with entries $(F_1)_{vv}$, replace $F,G$ by $FJ^{-1},JG$. The first diagonal entries are now identities.

Since the matrices are row-finite, $FG=e$ and $GF=1$ hold also on the products. Define
\[
 H=a(S)F,\qquad K=G b(S).
\]
The identities $HK=a(S)e b(S)=1$ and $KH=GeF=1$ follow from \eqref{eq:idempotent}. All factors preserve the corresponding copies of $B_0$, so $H,K$ restrict to inverse maps of $B_0$. They have identity diagonal. Since a cover has no intermediate vertex, on every arrow $v\to w$ we have
\begin{equation}\label{eq:cover}
 H_{wv}=(F_1)_{wv}+S_{wv},\qquad K_{wv}=(G_1)_{wv}+S_{wv}.
\end{equation}

Call $w$ good if for all $v\in \partial w$,
\begin{equation}\label{eq:good}
 H_{wv}\left(\frac{\alpha_v}{a_wb_w}\right)=
 K_{wv}\left(\frac{\alpha_v}{a_wb_w}\right)=\alpha_w.
\end{equation}
Fractions acting on $E_v$ are always taken in $A_v$.

\begin{lemma}\label{lem:good}
Every tree contains a good vertex.
\end{lemma}
\begin{proof}
Fix the tree, with predecessor set $G_*$ and $L_*=\downarrow G_*$. For the empty predecessor set there is nothing to check. On any branch $r$, $Y_r^{L_*}$ is a unit at each $A_v$ for $v\in G_*$, since no vertex of the tree belongs to $L_*$. For these finitely many $v$ the images of $\beta_v/Y_r^{L_*}$ under $F_1$ and $G_1$ have finite support in $B$. Choose a natural number bounding the word lengths in the tree of all their support vertices. Uncountably many branches have a common bound $n$, since the set of binary branches is uncountable. Since there are only finitely many words of length $n+1$, choose two distinct such branches agreeing on their first $n+1$ bits. At their first divergence $w$, order the branches $r,s$ so that
\[
 Y_r^{L_*}=a_wY_r^{\downarrow w},\qquad Y_s^{L_*}=b_wY_s^{\downarrow w}.
\]
Indeed $\downarrow w$ adds only $w$ to $L_*$. For $M=F_1,G_1$ and $v\in G_*$ this gives
\[
 M_{wv}(\beta_v/a_w)=Y_r^{\downarrow w}M_{wv}(\beta_v/Y_r^{L_*})=0,
\]
since $Y_r^{\downarrow w}$ is in $D$ and $w$ lies beyond the bound. The other branch gives $M_{wv}(\beta_v/b_w)=0$. In $A_v$ the other predecessors have zero $t$-variables. Thus \eqref{eq:ring} gives
\[
 u_w\frac{\beta_v}{b_w}-c_w\frac{\beta_v}{a_w}
 =\frac{t_v\beta_v}{a_wb_w}=\frac{\alpha_v}{a_wb_w}.
\]
Both maps kill this vector in component $w$. Equations \eqref{eq:test} and \eqref{eq:cover} prove \eqref{eq:good}.
\end{proof}

\section{Choice of vertices and edge weights}\label{sec:choice}

We shall choose good vertices $w_{ij}$ for $0\le i<j$ in $\N$, all in distinct trees, with
\begin{equation}\label{eq:grid}
 \partial w_{ij}=\{w_{hi}:0\le h<i\}.
\end{equation}
Each vertex in row $i$ then has as its strict lower set exactly the selected vertices in columns $1,\ldots,i$. Indeed the predecessors make up column $i$, and for $i\ge1$ the predecessor $w_{i-1,i}$ has all earlier columns below it by induction. In particular vertices of the same column are incomparable. Every infinite directed path consisting entirely of selected vertices is admissible, since all predecessors of selected vertices are selected and the trees are distinct.

We describe the choices on the incoming edges of a candidate $w$ when its entire strict lower set has been fixed. For a finite directed path $\pi=(u,\ldots,v)$ in that lower set, denote by $d_f$ the weight already assigned to an edge $f$ of $\pi$, and put
\[
 x_\pi=\left(\prod_{f\in\pi}d_f\right)\alpha_u\in\ker t_u.
\]
The product ranges over edges, and a one-vertex path has product one. Each weight will be a unit at its source and thus at every earlier vertex by localization.

\subsection{Eliminating components outside a path}
Fix $v\in \partial w$. There are only finitely many paths ending at $v$, since $\downarrow v$ is finite. Regard their $x_\pi$ as vectors in $B_0$ supported at their starting vertices. For $M=H,K$, each $Mx_\pi$ has finite support. Let $J_{wv}$ be the union of these supports restricted to the vertices $z$ satisfying $z>v$ and $w\nleq z$. Such $z$ are incomparable with $w$, since $v\to w$ is a cover. For each $z\in J_{wv}$ choose $m_z\ge1$ such that $Q_z^{m_z}$ kills all the indicated values at $z$. This is possible by \eqref{eq:dual}. Put
\begin{equation}\label{eq:weight}
 A_{wv}=\prod_{z\in J_{wv}}Q_z^{m_z},\qquad
 d_{wv}=\frac{A_{wv}}{A_{wv}+Q_w}\cdot\frac{1}{a_wb_w}.
\end{equation}
All the variables here are external to $\downarrow v$, and $A_{wv}$ does not involve $Q_w$. Hence $d_{wv}\in K_v\unit$. In $A_w$ the first fraction is a unit of residue one, since $A_{wv}$ is external and $Q_w\in\m_w$. By $A_w$-linearity and \eqref{eq:good},
\begin{equation}\label{eq:weighted}
 M_{wv}(d_{wv}\alpha_v)=\alpha_w\qquad(M=H,K).
\end{equation}
For any $z>v$ with $w\nleq z$, the variables $a_w,b_w,Q_w$ are external to $\downarrow z$. The residue of $A_{wv}+Q_w$ is nonzero since $Q_w$ is independent of the other external variables. Thus $d_{wv}$ is defined in $A_z$ and its image in $A_u$ equals the weight used at any starting vertex $u\le v$. We obtain
\begin{equation}\label{eq:kill}
 M_{zu}(d_{wv} x_\pi)=d_{wv}M_{zu}(x_\pi)=0\qquad(M=H,K).
\end{equation}
For $z\in J_{wv}$ the numerator kills the value. Outside $J_{wv}$ the value was already zero.

\subsection{Keeping coefficients invertible}
Having assigned the incoming weights at $w$, form $x_\pi$ also for each path $\pi=(u,\ldots,w)$ ending at $w$, and put
\[
 \eta_\pi=H_{wu}(x_\pi)\in E_w.
\]
For each of these finitely many functionals record its values on all monomials in the internal variables of $\downarrow w$. Only finitely many are nonzero, by \eqref{eq:dual} and finiteness of the set of variables. Express these values as rational functions over $k$ in the defining variables of $K_w$. Form a set $C(w)$ by including
\begin{enumerate}
\item every external vertex whose coordinates occur explicitly in the expressions,
\item for each parameter $y_s^{\downarrow w}$ occurring in them, all vertices of the sets $T_{s,h}$ with $h\notin I_s(\downarrow w)$.
\end{enumerate}
Thus $C(w)$ is countable and disjoint from $\downarrow w$. If $z\ge w$ and $\downarrow z\cap C(w)=\varnothing$, all recorded values lie in the image of $K_z\to K_w$. Indeed the displayed external coordinates remain external and \eqref{eq:transfer} gives $y_s^{\downarrow w}=y_s^{\downarrow z}$ for all the parameters used. In particular each nonzero value comes from a unit at $z$.

\begin{lemma}\label{lem:selection}
The vertices and weights can be chosen as in \eqref{eq:grid}--\eqref{eq:weight} so that $C(w)$ contains no selected vertex for any selected $w$.
\end{lemma}
\begin{proof}
Complete the columns in increasing order, starting with the empty column zero. Immediately after completing column $i$, prepare a set of candidates for row $i$. Its predecessor set is column $i$, an antichain as seen above. Choose one good vertex in each of the $\aleph_2$ trees for this set by Lemma~\ref{lem:good}. Every earlier selected vertex lies strictly below every new candidate. All weights in its strict lower set are therefore fixed, so we can assign its incoming weights and record its set $C$ immediately.

For a current set $U$ of $\aleph_2$ candidates, exclude from selection every vertex $s$ for which
\[
 |\{y\in U:s\notin C(y)\}|<\aleph_2 .
\]
Only countably many vertices are excluded by $U$. Otherwise choose $\aleph_1$ such vertices. Each displayed set has cardinal at most $\aleph_1$, and so does their union. A candidate outside the union would have uncountably many vertices in its countable set $C$.

To form column $j$, select $w_{ij}$ for $i=0,\ldots,j-1$ successively from the current row sets. Avoid the vertices excluded by any current set, the sets $C$ of all earlier selections, and all previously used trees. At each step there are finitely many current sets and finitely many earlier selections. Each tree contributes at most one candidate to a given row, so these omissions leave a choice. After selecting $s$, discard from every current set all $y$ with $s\in C(y)$ and all candidates in the tree of $s$. By the exclusion rule each row still has $\aleph_2$ candidates. Recompute the excluded vertices from these reduced sets before the next choice. For a row prepared later, $s$ belongs to the strict lower set of all its candidates and hence to none of their sets $C$. This proves both directions of the avoidance assertion.
\end{proof}

\section{A single input for an infinite path}\label{sec:last}

Fix the choices of Lemma~\ref{lem:selection}. Each $x=(x_i)_{i\ge0}\in[\N]^\omega$ gives an admissible path $\gamma=(v_i)_{i\ge0}$ by
\[
 v_i=w_{x_i,x_{i+1}}.
\]
Indeed, $v_i\in \partial v_{i+1}$ by \eqref{eq:grid}. For its edge $v_i\to v_{i+1}$ write $d_i,A_i,J_i$ for the data in \eqref{eq:weight}. We require an input at $v_0$ which incorporates the factors $d_i$ for all finite prefixes. The variables of \eqref{eq:transfer} serve this purpose.

\subsection{The input and its support}
Take two auxiliary families $s,s'$ whose factors at $i$ are $A_i$ and $A_i+Q_{v_{i+1}}$, respectively. Give both factors the same set of marks
\[
 J_i\cup\{v_{i+1}\}.
\]
Each mark is strictly greater than $v_i$, so a fixed vertex $z$ can be marked only for $v_i\in \downarrow z$, a finite set. Both factors are nonzero since $A_i$ does not involve $Q_{v_{i+1}}$. At $\downarrow v_n$ each family has exactly the indices $i<n$ in its set $I$. Indeed for $i<n$ the mark $v_{i+1}$ belongs to $\downarrow v_n$, while for $i\ge n$ all marks are strictly above $v_n$. For $\gamma$ the corresponding vertices are $v_0,\ldots,v_n$.

Define
\begin{equation}\label{eq:tail}
 T_n=\frac{y_s^{\downarrow v_n}}{y_{s'}^{\downarrow v_n}Z_\gamma^{\downarrow v_n}}\in K_{v_n}\unit .
\end{equation}
For $p\le n$, transferring the two auxiliary parameters adds the factors with $p\le i<n$. Transferring the path parameter adds the factors $a_{v_{i+1}}b_{v_{i+1}}$ over the same range. Thus in $A_{v_p}$ we have
\begin{equation}\label{eq:Tp}
 T_p=\left(\prod_{p\le i<n}d_i\right)T_n.
\end{equation}
Here and below a scalar from a later ring acts at an earlier vertex through localization. For $M=H,K$, the $A_{v_n}$-linearity of the component gives
\begin{equation}\label{eq:column}
 M_{v_n v_p}(T_p\alpha_{v_p})
 =T_n M_{v_n v_p}\left(\left(\prod_{p\le i<n}d_i\right)\alpha_{v_p}\right).
\end{equation}
In particular the nonvanishing of the left side depends only on the finite path from $v_p$ to $v_n$, since $T_n$ is a unit at the target and the edge weights have been fixed once for all paths.

\begin{lemma}\label{lem:path}
Let $b_0\in B_0$ have the single entry $T_0\alpha_{v_0}$ at $v_0$. Both $Hb_0$ and $Kb_0$ are supported on $\gamma$.
\end{lemma}
\begin{proof}
Only vertices $z\ge v_0$ need be considered. Take such a $z$ off the path and take the largest $i$ with $v_i\le z$, which exists because $\downarrow z$ is finite. Then $z>v_i$ and $v_{i+1}\nleq z$. For the prefix $\pi=(v_0,\ldots,v_i)$, \eqref{eq:Tp} gives
\[
 T_0\alpha_{v_0}=T_{i+1}d_i x_\pi.
\]
By \eqref{eq:kill} the $(z,v_0)$ component kills $d_i x_\pi$. We show that $T_{i+1}$ comes from a unit of $A_z$.

Put $U=\downarrow v_{i+1}\cup \downarrow z$. Enlarging $\downarrow v_{i+1}$ to $U$ adds no indices for the three parameters in \eqref{eq:tail}. Every later auxiliary mark lies strictly above some $v_j$ with $j\ge i+1$, and every later path vertex is above $v_{i+1}$. If any belonged to $\downarrow z$ we would have $v_{i+1}\le z$. Thus $I_a(U)=I_a(\downarrow v_{i+1})$ for $a=s,s',\gamma$. The three superscripts in $T_{i+1}$ may be changed to $U$. Going from $\downarrow z$ to $U$ adds only factors whose marks avoid $\downarrow z$, so these are units in $K_z$. By \eqref{eq:transfer} each parameter with superscript $U$ is therefore a unit in $A_z$. The resulting quotient maps to $T_{i+1}$ in $A_{v_0}$ by the same relations. The desired vanishing now follows from $A_z$-linearity.
\end{proof}

\subsection{The last column}
For the path defined by $x$ put
\[
 d(x)=\max\{n:K_{v_n v_0}(T_0\alpha_{v_0})\ne0\}.
\]
The maximum is finite since $K$ preserves $B_0$. Equations \eqref{eq:weighted} and \eqref{eq:column} give $T_1\alpha_{v_1}$ at $v_1$, so $d(x)\ge1$. For each $n$ the test in the maximum uses only $x_0,\ldots,x_{n+1}$ by \eqref{eq:column}. Thus $\{d>j\}$ is a union of cylinders for every $j$. Choose $x$ by Lemma~\ref{lem:ramsey} so that
\begin{equation}\label{eq:last}
 \ell_p=p+d(\sigma^p x)\quad\text{increases strictly with }p.
\end{equation}
On this fixed path, the last index $n$ with $K_{v_n v_p}(T_p\alpha_{v_p})\ne0$ is $\ell_p$. Indeed the path for $\sigma^p x$ begins at $v_p$. Its parameters may differ from those for $x$, but in \eqref{eq:column} the product of the intervening weights is identical and the two outside factors differ by a unit of $K_{v_n}$. Earlier positions $n<p$ vanish by the order of the vertices.

\begin{proof}[Proof of Theorem~\ref{th:main}]
The ring and the injectives were constructed in Section~\ref{sec:ring}, and Section~\ref{sec:idempotent} gave $P\sq\simeq B\sq$. Under the assumption that $P$ is a direct sum of indecomposables we obtained $H,K$ and the path in \eqref{eq:last}. Take $b_0$ from Lemma~\ref{lem:path} for this path and set $z=Hb_0$. Its finite support lies on the path. Its entry at $v_p$ is, by \eqref{eq:column},
\[
 z_p=T_p\eta_p,\qquad
 \eta_p=H_{v_p v_0}\left(\left(\prod_{i<p}d_i\right)\alpha_{v_0}\right).
\]
This $\eta_p$ is the functional recorded at $v_p$ for the prefix through $v_p$. We have $\eta_0=\alpha_{v_0}$ by the identity diagonal and $\eta_1=\alpha_{v_1}$ by \eqref{eq:weighted}.

Process the indices in the support of $z$ in increasing order. At each step that is not skipped we multiply the entire vector by a monomial in $D$. Write $R_*$ for the product so far, initially one. If $R_*z_p=0$, skip this index. Otherwise $R_*\eta_p\ne0$. By \eqref{eq:socle} choose an internal monomial $r_p$ of maximal degree with $r_pR_*\eta_p\ne0$. Then
\begin{equation}\label{eq:lambda}
 r_pR_*z_p=T_p\lambda_p\alpha_{v_p},\qquad
 \lambda_p=\eta_p(R_*r_p)\ne0.
\end{equation}
The monomial $R_*r_p$ is internal at $v_p$, since $\downarrow v_j\subseteq \downarrow v_p$ for $j\le p$. Hence $\lambda_p$ is among the recorded values. For each $n\ge p$ every vertex of $\downarrow v_n$ is selected, so $\downarrow v_n\cap C(v_p)=\varnothing$ by Lemma~\ref{lem:selection}. There is therefore a $\lambda_{p,n}\in K_{v_n}\unit$ mapping to $\lambda_p$ in $K_{v_p}$. Consequently
\[
 K_{v_n v_p}(r_pR_*z_p)=\lambda_{p,n}K_{v_n v_p}(T_p\alpha_{v_p}).
\]
The last nonzero position on the path of this column is exactly $\ell_p$. Replace $R_*$ by $r_pR_*$ and continue. All subsequent multipliers belong to $D$, so by $D$-linearity they can only shrink the support of each column already processed.

At index zero the only possible monomial is $1$. Thus index one is not skipped. Let $m\ge1$ be the last index at which a monomial was chosen and denote the final product by $R_{\rm fin}$. At position $\ell_m$ the $m$th column of $K(R_{\rm fin}z)$ contributes a nonzero value, since no multiplier was added after step $m$. Every earlier processed column vanishes there by \eqref{eq:last}, and every skipped entry remains zero. Hence $K(R_{\rm fin}z)$ has a nonzero entry at $v_{\ell_m}$. Yet
\[
 K(R_{\rm fin}z)=R_{\rm fin}KHb_0=R_{\rm fin}b_0
\]
is supported at most at $v_0$. Since $\ell_m\ge m+1$, this contradiction proves the theorem.
\end{proof}

\medskip
\noindent{\small\scshape Zhili College, Tsinghua University, Beijing 100084, China}\par
\noindent{\small\textit{Email address}: \href{mailto:tangqy24@mails.tsinghua.edu.cn}{\texttt{tangqy24@mails.tsinghua.edu.cn}}}
\end{document}